\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=24mm,vmargin=23mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage[colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{orcidlink}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\Hc}{H_{\mathrm c}}
\newcommand{\Hb}{H_{\mathrm{cb}}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\alt}{\mathrm{alt}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title[Third continuous bounded cohomology in real rank one]{Vanishing of the third continuous bounded cohomology
  of $F_{4(-20)}$ and comparison in real rank one}
\author[Ivan Pavlov]{Ivan Pavlov\,\orcidlink{0009-0007-8035-9871}}
\date{}
\hypersetup{pdfauthor={Ivan Pavlov},pdftitle={Vanishing of the third continuous bounded cohomology of F4(-20) and comparison in real rank one}}
\begin{document}
\maketitle

\begin{theorem}\label{main}
Let $G$ be a connected simple Lie group of real rank one with finite centre.
With trivial real coefficients and unreduced cohomology, comparison gives
\[
 c_G^3\colon \Hb^3(G)\xrightarrow{\ \cong\ }\Hc^3(G)
 \cong
 \begin{cases}
 \R & \text{if $G$ is locally isomorphic to $\PSL_2(\C)$},\\
 0 & \text{otherwise}.
 \end{cases}
\]
In particular $\Hb^3(F_{4(-20)})=0$.
\end{theorem}

Blatz \cite[Question~6.3.1(i)]{Blatz} asks whether the boundary methods
of Bucher and Savini yield injectivity for $\Sp(n,1)$ and $F_{4(-20)}$.
Our proof answers the degree-three part affirmatively using the method
of \cite[Remark~2.4.8]{Blatz}. Blatz also conjectures that the orbit
space of generic boundary triples is compact exactly for products of
rank-one groups \cite[Remark~2.5.8 and Question~6.3.1(ii)]{Blatz}.
Lemma~\ref{compact} proves compactness in the simple rank-one case.
The classical cases of Theorem~\ref{main} are covered by \cite[Theorem~1]{P}.

\section{Compact representatives for triples}

Write $G=KAN$ in Iwasawa form, $M=Z_K(A)$ and $P=MAN$.
Let $X=G/P$ and write $X^{(j)}$ for ordered $j$-tuples of distinct
points. Choose $w\in N_K(A)$ representing the nonidentity Weyl element.
Put $\xi=P$ and $\eta=wP$. The rank-one Bruhat decomposition gives
\[
 X=\{\xi\}\sqcup N\eta,\qquad
 L=\operatorname{Stab}_G(\xi,\eta)=P\cap wPw^{-1}=MA .
\]
Thus $X^{(2)}=G/L$ and $U\mapsto\exp(U)\eta$ identifies
$\mathfrak n=\operatorname{Lie}(N)$ diffeomorphically with $X\setminus\{\xi\}$.
In the notation of \cite[Remarks~2.5.7--2.5.8]{Blatz},
$N_{\mathrm{opp}}=N\setminus\{1\}$.

\begin{lemma}\label{compact}
There is a compact subset of $X^{(3)}$ meeting every $G$-orbit.
\end{lemma}
\begin{proof}
Normalize the first two points to $(\xi,\eta)$. The third is $\exp(U)\eta$
for a unique $U\ne0$. Let $\alpha$ be the indivisible positive restricted
root and write $U=V+Z$ in $\mathfrak g_\alpha\oplus\mathfrak g_{2\alpha}$,
allowing the second summand to be zero. For $a_t=\exp(tH)$ with
$\alpha(H)=1$ and $H\in\mathfrak a=\operatorname{Lie}(A)$ we have
\[
 a_t\exp(U)\eta=\exp(e^t V+e^{2t}Z)\eta .
\]
Choose Euclidean norms and put $\rho(U)=(\|V\|^4+\|Z\|^2)^{1/4}$.
Then $\rho(\Ad(a_t)U)=e^t\rho(U)$. Taking $t=-\log\rho(U)$ gives
\[
 C=\{(\xi,\eta,\exp(U)\eta):\rho(U)=1\},\qquad GC=X^{(3)}.
\]
The level set is closed and bounded in $\mathfrak n$ and excludes $0$.
Its image is compact, avoids $\eta$ in the third coordinate and stays
in the open cell, hence avoids $\xi$ as well.
\end{proof}

For the Cayley plane, $X\simeq S^{15}$ and the two root spaces have
dimensions $8$ and $7$ \cite[(9.12)--(9.14), Thm.~9.9, Prop.~11.2]{N}.
The level set includes both $V=0$ and $Z=0$ directions.

\begin{proof}[Proof of Theorem~\ref{main}]
In rank one generic tuples are pairwise distinct tuples \cite[\S2]{BS}.
By Lemma~\ref{compact}, $G\backslash X^{(3)}$ is a continuous image of $C$,
hence compact. Thus every continuous invariant primitive on generic
triples is bounded, giving boundary injectivity \cite[Prop.~6(1)]{BS}
also for alternating cochains. Since $A\simeq\R$, we have
$\Hc^2(A)^w=0$, so \cite[Prop.~3]{BS} gives injectivity of $c_G^3$.

By \cite[Thm.~1]{D}, $\Hc^3(G)$ vanishes except in complex type,
where it has dimension one. A complex simple group has real rank equal
to its complex rank, so the only exceptional adjoint group is $\PSL_2(\C)$.
Its $\Hb^3$ is spanned by the nonzero bounded volume class
\cite[Thm.~2]{BBI}. Finite central quotients preserve both theories by
averaging, so injectivity between one-dimensional spaces gives surjectivity.
\end{proof}

\newpage
\section{A stronger vanishing statement on the boundary}

Equip $X$ with the smooth measure class. Let $L^0_{\alt}$ denote finite
measurable alternating functions modulo null sets, and let $d$ be the
alternating sum of coordinate deletions starting with sign $+$.

\begin{proposition}\label{zero}
Suppose $G$ is as in Theorem~\ref{main} and is locally isomorphic to
$\Sp(n,1)$, $n\ge2$, or $F_{4(-20)}$. Then
\[
 L^0_{\alt}(X^3)^G=0,\qquad
 \ker\bigl(d\colon L^0_{\alt}(X^4)^G\longrightarrow
 L^0_{\alt}(X^5)^G\bigr)=0 .
\]
\end{proposition}
\begin{proof}
\emph{The symmetry of a triple.}
We first show that for every $U=V+Z$ there exists $m\in M$ with
$\Ad(m)U=-U$. We can use the standard groups since the central
isogenies to the common adjoint group carry $M$ onto its counterpart
there. Indeed a lift in $K$ centralizes $A$ if it does so modulo the
finite centre, by connectedness of $A$.
Use the root space actions in \cite[\S2 and proof of Lemma~5.1(ii),(iii)]{FW}
(the opposite root spaces are $M$-equivalent by the Cartan involution).

For $\Sp(n,1)$ the two spaces are $\HH^{n-1}$ and
$\operatorname{Im}\HH$. The $\Sp(1)$ factor acts by conjugation on the
second, so can send $Z$ to $-Z$. The commuting $\Sp(n-1)$ factor fixes
that space and is transitive on each sphere in the first, so can then
send the transformed $V$ to $-V$.
For $F_{4(-20)}$, $\Spin(7)$ acts on $\R^8$ by the spin representation
and on $\R^7$ through $\mathrm{SO}(7)$. Send $Z$ to $-Z$ first.
The stabilizer of a unit vector in the latter direction is
$\Spin(6)\cong\mathrm{SU}(4)$, transitive on the unit sphere in
$\R^8\cong\C^4$. If $Z=0$, use any unit direction. In both cases the
second step is unnecessary when $V=0$.

Write $n_U=\exp(U)$. The element $r_U=n_Um$ fixes $\xi$ and exchanges
$\eta$ and $n_U\eta$, since $mn_Um^{-1}=n_U^{-1}$.

\emph{Passing to measurable classes.}
The element exchanging two points depends on the triple, so invariance
almost everywhere for each fixed group element needs some care.
Given a class in $L^0_{\alt}(X^3)^G$, choose a Borel representative
$f$ and antisymmetrize it to make it pointwise alternating. Pull it
back along
\[
 Q\colon G\times(\mathfrak n\setminus\{0\})\longrightarrow X^{(3)},
 \qquad Q(g,U)=(g\xi,g\eta,gn_U\eta).
\]
This is a surjective submersion. The first two coordinates come from the
orbit submersion and varying $U$ supplies all third-coordinate
directions. In countably many local product charts Fubini shows that
a set is null if and only if its preimage is null, using Haar measure
times Lebesgue measure upstairs. For $F=f\circ Q$ and every fixed $h\in G$,
$F(hg,U)=F(g,U)$ almost everywhere. Fubini and the change of variables
$(h,g)\mapsto(hg,g)$ show that for almost every $U$, $F(\cdot,U)$ is
essentially constant. Fix such a $U$. Pointwise alternation gives
\[
 F(gr_U,U)=-F(g,U).
\]
Right translation preserves the Haar measure class, so the constant is
zero. This argument requires no measurable choice of $r_U$.
Since $X^{(3)}$ is conull, the first assertion follows.

\emph{Cocycles on quadruples.}
We have $\Hc^3(G)=0$ by \cite[Thm.~1]{D}. By Monod's rank-one boundary
theorem \cite[Thm.~A]{M}, any invariant measurable alternating
$3$-cocycle $b$ has the form $df$ for some $f\in L^0(X^3)^G$.
Normalized alternation commutes with $d$, so
$b=d(\operatorname{Alt}f)=0$ by the first assertion.
\end{proof}

In particular the bounded alternating boundary complex has no nonzero
$3$-cocycles in these cases. As $P$ is amenable this complex computes
$\Hb^*(G)$ \cite[\S7.5]{MB}, giving a second proof of vanishing.

\newpage
\section{Verification of the measurable comparison criterion}

Here is a second way to deduce injectivity from Lemma~\ref{compact}
for all the groups of Theorem~\ref{main}. Compact representatives alone
do not bound an invariant measurable function. The extra hypothesis in
\cite[Lemma~2]{P} is that its coboundary is essentially bounded.
The boundary $X$ is compact and smooth, and the diagonal in $X^2$ is
null, so the open orbit $X^{(2)}$ is conull. Together with
Lemma~\ref{compact} this verifies the geometric assumptions of that
estimate.

By \cite[Prop.~3]{P} it now suffices to check that $c_P^3$ and $c_L^2$
are injective, that $c_P^2$ is surjective, and that the horizontal
differential from the point column to the pair column is surjective on
vertical cohomology in degree one. The measurable columns in question
are
\[
 A_0^{i,j}=L^0(G^{j+1}\times X^{i+1})^G,\qquad i=0,1,\quad j\ge0,
\]
with vertical differential $\delta$ deleting group variables and
horizontal differential $d$ deleting boundary variables, both with
alternating signs.

\emph{Stabilizers.}
Both $P$ and $L$ are amenable since $M$ is compact, $A$ abelian and
$N$ nilpotent. Thus the sources $\Hb^3(P)$ and $\Hb^2(L)$ vanish.
Restriction gives $\Hc^2(P)\cong\Hc^2(A)=0$ by \cite[Prop.~3.1]{M},
which gives the required degree-two surjectivity for $P$.

\emph{The two faces.}
Let $\chi(ma_t n)=t$. This character generates $\Hc^1(P)$ by
\cite[Prop.~3.1]{M}, and $\chi|_L$ generates $\Hc^1(L)$ since $M$ is compact.
The two projections $G/L\to G/P$ send $gL$ to $gP$ and $gwP$.
Their difference induces the map on vertical cohomology
\[
 \Hc^1(P)\longrightarrow\Hc^1(L),\qquad \chi\longmapsto
 \bigl[\ell\longmapsto\chi(w^{-1}\ell w)-\chi(\ell)\bigr]
 =-2\chi|_L,
\]
since $w$ normalizes $M$ and inverts $A$. This is the degree-one case
of \cite[Prop.~4.1]{M} in rank one.

For an explicit check in the measurable model, write $g=na_t k$
in the reverse Iwasawa decomposition and set $B(g)=t$. Then
$B(pg)=B(g)+\chi(p)$, so $\delta B(g_0,g_1)=B(g_1)-B(g_0)$ is
$P$-invariant. In the column model of \cite[\S2]{P}, a $P$-invariant
cochain $\phi$ on $G^2$ corresponds to
$(\mathbf g,sP)\mapsto\phi(s^{-1}\mathbf g)$. Thus the second pullback
minus the first, applied to $\delta B$, gives $\delta D$ with
$D(g)=B(w^{-1}g)-B(g)$. We have
$D(\ell g)-D(g)=-2\chi(\ell)$. If $\delta D=\delta D_0$ for some
$D_0\in L^0(G)^L$, Fubini would make $D-D_0$ essentially constant,
contradicting this identity for $\ell=a_1$. Thus the map onto the
one-dimensional target is surjective, without evaluating any
measurable class on a null subgroup. This verifies all three conditions.


\begin{thebibliography}{BBI}
\raggedright
\setlength{\itemsep}{2pt}
\bibitem[B]{Blatz} A.~Blatz, \emph{The low-degree bounded cohomology of classical groups},
KIT dissertation (2026), \href{https://doi.org/10.5445/IR/1000194533}{doi:10.5445/IR/1000194533}.
\bibitem[BBI]{BBI} M.~Bucher, M.~Burger and A.~Iozzi, \emph{The bounded Borel class and complex representations of 3-manifold groups}, \arx{1412.3428}.
\bibitem[BS]{BS} M.~Bucher and A.~Savini, \emph{Continuous cochains on Furstenberg boundaries and injectivity of the comparison map}, \arx{2510.05333v2}.
\bibitem[D]{D} C.~De la Cruz Mengual, \emph{On the third-degree continuous cohomology of simple Lie groups}, \arx{1811.05726}.
\bibitem[FW]{FW} J.~Frahm and C.~Weiske, \emph{Symmetry breaking operators for real reductive groups of rank one}, \arx{1812.00697v2}.
\bibitem[M01]{MB} N.~Monod, \emph{Continuous bounded cohomology of locally compact groups}, Lecture Notes in Mathematics 1758, Springer (2001).
\bibitem[M]{M} N.~Monod, \emph{The cohomology of semi-simple Lie groups, viewed from infinity}, \arx{2011.12210}.
\bibitem[N]{N} A.~Nishio, \emph{The Iwasawa decomposition and the Bruhat decomposition of the automorphism group on certain exceptional Jordan algebra},
\href{https://doi.org/10.21099/tkbjm/1373893407}{Tsukuba J. Math. 37 (2013)}.
\bibitem[P]{P} I.~Pavlov, \emph{Isotropic lines and the third continuous bounded cohomology of classical groups}, \href{https://hexagonmath.org/2701.00520v1}{Hexagon 2701.00520v1}.
\end{thebibliography}
\end{document}